\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\FK}{\mathbb P_q}
\newcommand{\bK}{\overline K}
\newcommand{\one}{\mathbf 1}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\dia}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Ext}{\operatorname{ext}}
\newcommand{\law}{\overset{\mathrm d}=}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\calP}{\mathcal P}
\newcommand{\calB}{\mathcal B}
\newcommand{\calL}{\mathcal L}
\newcommand{\calN}{\mathcal N}
\newcommand{\scal}{\xi}
\newcommand{\arms}{\pi_1}
\newcommand{\e}{\zeta}
\newcommand{\supp}{\operatorname{supp}}
\title{Spin correlations and the magnetization field\\ of the critical three-state Potts model}
\author{Yan Ru Pei\\\texttt{yanrpei@gmail.com}}
\date{}
\hypersetup{pdftitle={Spin correlations and the magnetization field of the critical three-state Potts model},pdfauthor={Yan Ru Pei}}
\begin{document}
\maketitle
\begin{abstract}
We prove that the critical three-state Potts model on the square lattice has
whole-plane limits for all mixed spin correlations and for its magnetization
field, normalized by the FK one-arm probability. The correlations and the
field are Möbius covariant with spin dimension \(2/15\). The field converges
in law in \(H^{-s}_{\mathrm{loc}}(\C)\) for every \(s>1\) and is represented
by the interior-gasket measures of a uniformly two-coloured nested
\(\mathrm{CLE}_{24/5}\), with independent cube-root marks on primal clusters.
For FK weights \(1\le q<4\), we first factor the increasing event that
prescribed blocks are connected, allowing blocks to merge. Möbius inversion
then gives the probabilities of exact connectivity partitions. A
two-point estimate yields the field through ball averages and identifies
its canonical gasket representation without requiring convergence of the
individual lattice cluster measures.
\end{abstract}
\section{Main results}
\label{sec:intro}

Let \(\FK\) be the whole-plane critical Fortuin--Kasteleyn random-cluster
measure on \(\Z^2\) with cluster weight \(q\in[1,4)\). Its edge parameter is
\(\pc(q)=\sqrt q/(1+\sqrt q)\). The free and wired laws agree and their
clusters are finite almost surely
\cite[Theorem~1]{beffara-duminil-copin-2012}\cite[Theorems~2 and~3]{dst-2017}.
Write \(B_r(z)\) for an open Euclidean disc, and use the normalization
\[
  \arms(R)=\FK(0\leftrightarrow\Z^2\setminus B_R(0)).
\]
At \(q=3\), write \(\langle\cdot\rangle\) for expectation under the
infinite-volume critical Potts law and set
\(\sigma_x=\e^{s_x}\), where \(s_x\in\{0,1,2\}\) and
\(\e=\exp(2\pi i/3)\). In the Edwards--Sokal coupling the \(s_x\)
are constant on FK clusters and have independent uniform values from cluster
to cluster \cite[(4.89)--(4.91)]{grimmett-2006}.
The infinite-volume free and monochromatic Potts laws agree: their FK
marginals coincide, and the monochromatic boundary influences only infinite
wired clusters in the infinite-volume coupling.

\begin{theorem}[Spin correlations]\label{thm:spin}
Let \(n\ge2\), let \(z_1,\ldots,z_n\in\C\) be distinct, and let
\(x_j^N\in\Z^2\) satisfy \(x_j^N/N\to z_j\).
For each \(k\in\{1,2\}^n\) the limit
\[
  S_k(z)=\lim_{N\to\infty}\arms(N)^{-n}
              \Big\langle\prod_{j=1}^n\sigma_{x_j^N}^{k_j}\Big\rangle
\]
exists, depends only on \(z\), and satisfies
\[
  S_k(\varphi(z))=\prod_{j=1}^n|\varphi'(z_j)|^{-2/15} S_k(z)
\]
for Möbius maps \(\varphi\) finite at every \(z_j\). The correlation
vanishes at every mesh if \(\sum_j k_j\not\equiv0\pmod 3\); otherwise
\(S_k(z)>0\). With a constant \(C_2>0\) independent of the points,
\(S_{(1,2)}(z)=C_2|z_1-z_2|^{-4/15}\).
\end{theorem}

For test functions \(f\in C_c^\infty(\C;\C)\), define
\[
  \Phi_N(f)=\frac{1}{N^2\arms(N)}
        \sum_{x\in\Z^2} f(x/N)\sigma_x .
\]
The field acts complex linearly on test functions.

\begin{theorem}[The magnetization field]\label{thm:field}
For every \(s>1\), the random distributions \(\Phi_N\) converge in law
in \(H^{-s}_{\mathrm{loc}}(\C;\C)\) to a field \(\Phi\).
For \(m,m'\ge0\), the mixed moments of \(\Phi_N\) converge to
\begin{multline*}
 \E\biggl[\prod_{i=1}^m \Phi(f_i)
       \prod_{j=1}^{m'}\overline{\Phi(g_j)}\biggr]\\
 =\int_{\C^{m+m'}}\prod_{i=1}^m f_i(z_i)
       \prod_{j=1}^{m'}\overline{g_j(w_j)}
       S_{(1^m,2^{m'})}(z,w)\dd z\dd w .
\end{multline*}
Here the kernels of orders zero and one are \(1\) and \(0\), respectively.
The integrals converge absolutely and vanish unless \(m\equiv m'\pmod 3\).
In particular, for \(f\ne0\),
\[
  \E|\Phi(f)|^2=C_2\iint_{\C^2}
     f(z)\overline{f(w)}|z-w|^{-4/15}\dd z\dd w>0.
\]
The field is invariant in law under multiplication by \(\e\) and complex
conjugation. If \(\varphi\) is a Möbius map and
\(\mathcal D_\varphi=\{f\in C_c^\infty(\C;\C):\varphi(\infty)\notin\supp f\}\),
then
\[
  (\Phi(f))_{f\in\mathcal D_\varphi}\law
  \bigl(\Phi\bigl((f\circ\varphi)|\varphi'|^{2-2/15}\bigr)\bigr)_{f\in\mathcal D_\varphi}.
\]
The pulled-back test function is extended by zero near the pole of
\(\varphi\). In particular the law is translation and rotation invariant
and \(\Phi(f(\lambda\,\cdot))\law\lambda^{-2+2/15}\Phi(f)\) for \(\lambda>0\).
\end{theorem}

A whole-plane nested CLE has a tree structure given by immediate
containment. Choose one of its two proper colourings uniformly, with
types called primal and dual. For a loop \(L\), write \(K(L)\) for its
interior gasket and \(\mu_L\) for the associated Miller--Schoug measure,
as defined in Sections~\ref{sec:loops} and~\ref{sec:exponent}.

\begin{theorem}[Gasket representation]\label{thm:rep}
There is a realization of \(\Phi\) on a uniformly two-coloured
whole-plane nested \(\mathrm{CLE}_{24/5}\) with independent uniform
\(s_L\in\{0,1,2\}\), independent of the coloured ensemble, such that for
each \(f\in C_c^\infty(\C;\C)\),
\[
 \Phi(f)=\frac{c_*}{\ell}
      \lim_{\eps\downarrow0}
      \sum_{L\,\mathrm{primal}:\,\dia L\ge\eps}\e^{s_L}\mu_L(f)
       \quad\text{almost surely and in }L^2 .
\]
Here \(c_*\) is the normalization constant in the ball-neighbourhood
version of Miller--Yuan's gasket theorem and \(\ell\) is the sharp
CLE one-arm constant of Proposition~\ref{prop:exponent}; the normalization
of \(\mu_L\) and \(c_*\) is chosen consistently.
\end{theorem}

Camia and Feng proved the connection and spin-correlation limits for
FK--Ising and proposed a route to other Potts models
\cite[Theorem~1.1 and pp.~3, 5--6]{camia-feng-2024}. Camia obtained the
corresponding connectivity and divide-and-colour results for triangular
site percolation \cite[Theorems~1.5 and~1.7]{camia-2024}. At \(q=4\),
Averous, Duminil-Copin, He, Lammers and Manolescu proved connectivity and spin
limits \cite[Corollaries~1.3--1.4]{adhlm-2026}, and Chen and Xia constructed
the balanced fuzzy four-state Potts field \cite[Theorem~2.3, (5.4), Lemma~5.4]{chen-xia-2026}.
The independent cluster marks in Theorem~\ref{thm:rep} implement the
Potts field picture of Camia and Newman \cite[Section~4]{camia-newman-2009}.
The Ising constructions of Camia, Garban and Newman and Camia, Conijn
and Kiss use cluster areas and independent signs
\cite[Section~2]{cgn-2015}\cite{camia-conijn-kiss-2019}; the prospect of
extensions beyond Ising is also discussed by Cahen, Garban and Sepúlveda
\cite[Section~2.3]{cahen-garban-sepulveda-2026}.

A cluster event specifying an exact partition has both connectivity and
disconnection requirements. To use positive association, we instead
require the points of each prescribed block to connect and permit the
blocks to merge. The one-arm normalization then factors over the marked
points, with the same local factor for every choice of the other blocks.
The increasing events determine the exact-partition probabilities by
finite-poset Möbius inversion. The Edwards--Sokal average retains precisely
those exact partitions with neutral charge on each block. This gives the
spin limits without a four-arm estimate. The joint field law comes from
approximating cluster contributions by integrals over the centres of
small discs that hit them. Two-point connectivity controls the resulting
\(L^2\) error, and comparison with gasket content identifies the coefficients
of the limiting sum.

\section{Whole-plane loops and their clusters}
\label{sec:loops}

Throughout,
\[
 \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)},\qquad
 \xi_*=\frac{(8-\kappa)(3\kappa-8)}{32\kappa},\qquad d=2-\xi_* .
\]
Under \(\FK\) we draw the primal--dual interfaces as disjoint simple
curves along medial tiles. In mesh \(1/N\) write their ensemble as
\(\Gamma_N\). We use the whole-plane convergence theorem
\cite[Theorem~1.1(ii)]{fk-loop-limit}. It gives convergence of
\(\Gamma_N\) to whole-plane nested \(\mathrm{CLE}_\kappa\), denoted
\(\Gamma\), in the spherical matching topology, with multiplicity.
This is the whole-plane law of \cite[Section~2.3.2]{gmq-2021}, also
obtained as the large-domain limit in \cite[Appendix~A]{mww-2015}.
The matching neighborhoods come from a separable quasi-metric:
the distance under composition is at most twice the sum of the two
accuracies, accounting for the diameter threshold of unmatched loops. The resulting topology is metrizable. We use a Skorokhod
coupling and choose matchings with accuracy tending to zero.

Write \(\Int L\) and \(\Ext L\) for the points of nonzero and zero
winding of a loop \(L\), excluding its trace in both cases. We write
\(A\prec L\) if \(A\ne L\) and \(A\setminus L\subset\Int L\).
A child of \(L\) is a maximal loop strictly below \(L\) in this order.
Define
\begin{equation}\label{eq:gasket}
 S(L)=\Int L\setminus\bigcup_{A\text{ child of }L}\Int A,\qquad
 K(L)=\overline{S(L)},\qquad \bK(L)=K(L)\cup L.
\end{equation}

\begin{lemma}[Nesting and ball hits]\label{lem:topology}
Almost surely the following hold for all loops of \(\Gamma\).
\begin{enumerate}
\item The index off \(L\) takes the values \(0\) and one of \(\pm1\).
The interior is nonempty and bounded. For distinct loops \(A,L\),
\(A\setminus L\) is nonempty and is contained in exactly one of
\(\Int L,\Ext L\). If \(A\prec L\), then
\(\Int A\subset\Int L\), \(L\cap\Int A=\varnothing\), and
\(\dia A\le\dia L\). Unrelated loops have disjoint interiors and neither
trace meets the other's interior.
\item Each loop has a parent, and any two have a common ancestor.
The parent--child graph is a tree with two proper two-colourings.
A child \(A\) satisfies \(A\setminus L\subset S(L)\), and
\(\dia\bK(L)=\dia L\).
\item For a connected open set \(B\), the condition \(\bK(L)\cap B\ne\varnothing\)
is equivalent to \(B\not\subset\Ext L\) and \(B\not\subset\Int A\)
for every child \(A\) of \(L\). The condition is unchanged if \(\bK(L)\)
is replaced by \(S(L)\cup L\).
\end{enumerate}
\end{lemma}

\begin{proof}
For finitely many loops, their distinct matched approximants are disjoint
Jordan curves. Winding at a point off a trace is stable under the
parametrized loop convergence. The index takes a single nonzero value
as for a Jordan curve, and the branch construction in
\cite[Section~2.3.2]{gmq-2021} gives a point of nonzero index for each loop.
No loop is contained as a trace in another, by the non-crossing
condition of \cite[Definition~2.5]{gmq-2021}. If \(A\setminus L\) had
points both inside and outside \(L\), its Jordan approximant would meet
both sides of the approximant of \(L\). Thus the nesting of any pair is
eventually the same as that of its matched pair. Passing the Jordan
interior containments or disjointness statements to the limit gives (1).
In particular \(\Int L\cup L\subset\operatorname{conv}(L)\), since a ray
from outside the convex hull has zero winding.

Transitivity follows from the interior and trace containments. The
ancestors of a loop are totally ordered because they share its interior.
Choose a rational point in that interior. Its outward chain of nested
loops eventually contains any fixed disc around the point. Indeed the
diameters along that chain are bounded below, so only finitely many
members meet a given compact disc, by local finiteness
\cite[Definition~2.2 and Lemma~2.7]{gmq-2021}. A sufficiently large disc
contains any prescribed two loops. Between a loop and any chosen
ancestor the chain is finite by local finiteness within that ancestor's
convex hull. This proves the tree assertion. Children are unrelated,
so the portion of each child's trace off the parent lies in \(S(L)\).
The diameter equality follows from the convex hull containment and
\(L\subset\bK(L)\).

If \(B\) meets \(L\) or \(S(L)\), it cannot be contained in the exterior
or in a child's interior. The same implication holds if it meets the
closure of \(S(L)\), since \(B\) is open. Conversely, under the two
noncontainment conditions, \(B\) either meets \(L\) or contains a point
in \(\Int L\). A point of \(B\cap\Int L\) outside all child interiors
belongs to \(S(L)\). If it is inside a child, connectedness and
noncontainment force \(B\) to meet that child's boundary, which lies
in \(L\cup S(L)\).
\end{proof}

For deterministic \(w\) and \(a>0\), almost surely no loop has
\(\dist(w,L)=a\), \(\sup_{z\in L}|z-w|=a\), or \(\dia L=a\).
Each corresponding set of values is countable. Fubini with \(\dd a/a\)
and scale invariance about \(w\) show that the probability of hitting
a deterministic value is zero. Also \(w\) lies on no loop almost
surely. In fact for \(0<a<b\), a lattice interface of diameter greater
than \(b\) entering \(B_a(w)\) forces a primal and a dual crossing
from that disc, enlarged by one mesh, to distance of order \(b\).
The a priori arm bound in \cite[Proposition~2.2]{duminil-copin-manolescu-2022}
and the open-event direction of Portmanteau bound the continuum probability
by \(C(a/b)^c\). Let \(a\downarrow0\) and then take the union over \(b=1/j\).
The loops surrounding a deterministic \(w\) therefore form a bi-infinite
chain, by the nesting property in \cite[Remark~2.8]{gmq-2021} and the
outward-chain argument in Lemma~\ref{lem:topology}.

For a finite collection of disjoint closed discs \(\overline B_{r_j}(z_j)\),
a hit of all discs of a given subcollection of size at least two forces
a positive lower bound on the diameter of the hitting loop. For instance,
one uses the distance between any two of the closed discs in that
subcollection. Among loops of diameter bounded below whose augmented
gasket meets a given disc, there are finitely many. Those meeting a
larger compact disc are finite by local finiteness. Among loops avoiding
that disc, only the innermost loop enclosing it can contribute.

We record how these facts give convergence of disc events. For a lattice
cluster \(C\) with outer loop \(\lambda(C)\), the region inside that loop
and outside its children contains the cluster and is within a bounded
number of lattice steps of it. This follows by following the interfaces
around the occupied tiles: each boundary segment has a cluster vertex
on its inner side, and the holes are the domains of the child loops.
The tile convention of \cite[p.~8]{fk-loop-limit} keeps the primal
and dual interfaces disjoint. Thus the lattice disc-hit event is
sandwiched by the loop tests of Lemma~\ref{lem:topology}(3) with radii
shifted by \(O(N^{-1})\). Also
\(\dia C/N=\dia\lambda(C)+O(N^{-1})\) when \(\lambda(C)\) is in mesh
\(1/N\) units and \(C\) in lattice units. A loop hitting two separated
discs, or hitting one disc and reaching outside a larger fixed disc,
has diameter bounded below. A child enclosing one of the test discs
also has diameter bounded below.

In a bounded matching window these tests stabilize almost surely.
Nonzero winding of a point off a trace certifies nesting and matching
preserves the intermediate loops between any two comparable matched
loops. To compare types in different branches, include their common
ancestor and the finite tree paths to it in the window. A child with
a disc strictly inside it is matched, and a sequence of discrete
children contradicting the limiting test would give a distinct
macroscopic partner on a subsequence. Tangencies at a prescribed radius
have probability zero by the preceding countability argument.
For disc centres converging to their limiting centres the same
strict containment or strict hit tests apply. To remove the window,
if a cluster meets the fixed discs but its boundary loop avoids a
disc of radius \(R\) containing them, it reaches distance of order
\(R\). The probability of this for either type is at most \(CR^{-c}\)
by the arm bound, uniformly in large \(N\). In the continuum the
corresponding truncation error tends to zero by the finite-count
observation. For counts, each finite collection of contributing loops
can instead be matched first and Fatou's lemma applied.

\begin{proposition}[Transport under Möbius maps]\label{prop:transport}
Let \(\varphi\) be a Möbius map and \(\Gamma'=\varphi(\Gamma)\).
Almost surely there is a bijection \(\beta:\Gamma\to\Gamma'\) with
\(\bK'(\beta(L))=\varphi(\bK(L))\). Transporting the types by \(\beta\)
takes each proper colouring to a proper colouring, hence preserves the
law of the uniformly coloured augmented gaskets. The same conclusion
holds with independent marks attached to the loops and transported by
\(\beta\).
\end{proposition}

\begin{proof}
The pole \(o=\varphi^{-1}(\infty)\), if finite, lies on no loop. It lies
in no \(\bK(L)\) either, since a loop containing it in its interior has
a child containing it in its interior. The image ensemble has the
original law by \cite[Theorem~1.1]{gmq-2021}. For an affine map take
\(\beta(L)=\varphi(L)\). Otherwise the identity
\[
 \ind(\varphi L,\varphi z)=\ind(L,z)-\ind(L,o)
\]
follows by factoring \(\varphi(u)-\varphi(z)\) as a constant times
\((u-z)/(u-o)\). Thus the interior of a loop surrounding \(o\) becomes
its exterior including the old infinity, and the other interiors
are carried directly to interiors.

Index the chain surrounding \(o\) from the outside in as \((L_j)_{j\in\Z}\).
In the image, \(\varphi(L_j)\) has as children \(\varphi(L_{j-1})\)
and the images of the siblings of \(L_j\). Indeed a loop becomes
strictly below \(\varphi(L_j)\) precisely when it was neither \(L_j\)
nor strictly below \(L_j\). These maximal candidates are pairwise
unrelated in the image, and each remaining candidate lies below one
of them, either in a sibling subtree or below \(\varphi(L_{j-1})\).
Loops outside the chain keep their child relation after applying
\(\varphi\). Subtracting the new child interiors gives
\[
  S'(\varphi L_j)
   =\varphi\bigl((S(L_{j-1})\cup L_{j-1})\setminus L_j\bigr).
\]
The closure of the set on the right, with \(\varphi(L_j)\) adjoined,
is \(\varphi(\bK(L_{j-1}))\), since \(L_j\subset\bK(L_{j-1})\).
Set \(\beta(L_j)=\varphi(L_{j+1})\) and \(\beta(L)=\varphi(L)\)
outside the chain. The types of each image parent and child are
opposite: on the reversed chain they come from successive original
chain members, and at a sibling root they come from the original
sibling and its parent. All other adjacencies follow directly from
the old tree. The map of the two proper colourings is therefore a
bijection and permutations preserve the independent mark law.
\end{proof}

\section{Increasing connectivity events and exact partitions}
\label{sec:connectivity}

Order partitions of \([n]\) by refinement, so \(Q\ge\Pi\) means that
\(Q\) is coarser than \(\Pi\). Let \(\calP_n^*\) consist of partitions
whose blocks all have size at least two, and write \(\widehat 1\)
for the single-block partition. Denote by \(C_N(Q)\) the event that
within each block of \(Q\) all marked vertices belong to one FK cluster.
A cluster can realize several blocks. Write \(G_N(\Pi)\) for the event
that the cluster partition of the marked vertices equals \(\Pi\).
For lattice centres \(y_j\), or real centres in lattice units, let
\(D_N(y_j,r_j)=\Z^2\cap B_{r_jN}(y_j)\).
Let \(Y_N(Q;r,y)\) be the event that for every block of \(Q\) some
cluster meets each disc of that block. Use
\[
 A_N(r)=\FK(D_N(0,r)\leftrightarrow\Z^2\setminus B_N(0)).
\]
For the corresponding continuum events let \(Y_Q(r;z)\) be half the
expected number of types for which, for each block of \(Q\), some
augmented gasket of that type meets all its open discs. Let \(p(r)\)
be half the expected number of types with an augmented gasket meeting
\(B_r(0)\) whose loop is not contained in \(\overline B_1(0)\).

\begin{theorem}[Connection probabilities]\label{thm:fk}
For \(q\in[1,4)\), each \(Q\in\calP_n^*\), and distinct \(z_j\) with
\(x_j^N/N\to z_j\), the limit \(P_{C(Q)}(z)=
\lim_N\FK(C_N(Q))/\arms(N)^n\) exists in \((0,\infty)\) and
depends only on \(z\). For every \(s_j>0\),
\begin{equation}\label{eq:disc-limit}
 P_{C(Q)}(z)=\lim_{\rho\downarrow0}
                 \frac{Y_Q((s_j\rho)_j;z)}{\prod_j p(s_j\rho)} .
\end{equation}
Both limits are uniform on compact sets of distinct configurations,
with scaled lattice approximation uniform on those sets. For
\(\Pi\in\calP_n^*\) the limit \(P_\Pi=\lim_N\FK(G_N(\Pi))/\arms(N)^n\)
exists and is nonnegative. With \(\mu_{\calP}\) the Möbius function
of the partition lattice,
\begin{equation}\label{eq:inversion}
 P_\Pi=\sum_{Q\ge\Pi}\mu_{\calP}(\Pi,Q)P_{C(Q)} .
\end{equation}
Both \(P_{C(Q)}\) and \(P_\Pi\) transform under \(\varphi\) by the factor
\(\prod_j|\varphi'(z_j)|^{-\xi_*}\), when all images are finite.
Writing \(P_n=P_{\widehat 1}\), one has \(P_{C(Q)}\ge P_n>0\).

If \(\Pi\) has singletons and \(T\) is the set of indices in its
non-singleton blocks, then for \(T\ne\varnothing\),
\[
  \frac{\FK(G_N(\Pi))}{\arms(N)^{|T|}}\longrightarrow P_{\Pi|_T}(z_T).
\]
If \(T=\varnothing\), then \(\FK(G_N(\Pi))\to1\).
\end{theorem}

The proof uses the ratio estimate of Appendix~\ref{app:mixing}. For a ball
centred at a marked vertex, an arm conditional on arbitrary far wiring
has an approximately universal law in a smaller box. This allows the
same reduction at one point in each block, one point at a time.
Camia and Feng use a one-arm coupling for FK--Ising
\cite[Section~3]{camia-feng-2024}. At \(q=4\), a two-point ratio
factorization is used in \cite[(4.7)--(4.8)]{cdh-2026}, and an additive
factorization for general partitions is used in
\cite[proof of Corollary~1.3]{adhlm-2026}.

\begin{lemma}[Replacing discs by points]\label{lem:factor}
Fix \(d_0\in(0,1]\), let the marked lattice points be separated by
at least \(4d_0N\), and take \(r_j\le r\) with \(r/d_0\) small and
\(rN\ge1\). Set
\[
 u=rN,\qquad u'=r^{2/3}d_0^{1/3}N,\qquad v=r^{1/3}d_0^{2/3}N .
\]
With \(\theta_j\) the probability of \(0\leftrightarrow\partial\Lambda_{u'}\)
under the limiting one-arm law from \(D_N(0,r_j)\), the probability of
\(C_N(Q)\) equals
\[
 (1+O((r/d_0)^c))\FK(Y_N(Q;r_\bullet,x))\prod_{j=1}^n\theta_j.
\]
The error is uniform in large \(N\) and the marked points for fixed
\(n,q\). At an individual replacement, discs at the other locations
may have real centres within one lattice unit of the corresponding
marked vertex. Also, for \(R\ge d_0\), with the same local factor,
\begin{equation}\label{eq:replace-arm}
 \arms(RN)=(1+O((r/d_0)^c))\theta_j
        \FK(D_N(0,r_j)\leftrightarrow\Z^2\setminus B_{RN}(0)).
\end{equation}
\end{lemma}

\begin{proof}
For fixed \(k\), call the stage \(k-1\) event \(H_-\) and the stage \(k\)
event \(H_+\), where a block's requirements are to contain each of its
already replaced points and meet each remaining disc.
Let \(x=x_k\) and \(a\) be its block. Expose edges outside the
edge set of \(\Lambda_v(x)\). Let \(T\) be the union of outside
clusters satisfying all requirements of \(a\) except at \(k\), and let
\(W\) indicate that every other block is already realized by an outside
cluster. Every requirement outside index \(k\) is beyond
\(\Lambda_{d_0N}(x)\). The block \(a\) has a far requirement, so
\(T\cap\Lambda_{v-1}(x)=\varnothing\). Define \(\widetilde H_-\)
by \(W=1\) and \(D_N(x,r_k)\leftrightarrow T\), and
\(\widetilde H_+\) by \(W=1\) and \(x\leftrightarrow T\).
They are increasing subsets of their respective \(H_\pm\).
Adding outside edges preserves each realized requirement and enlarges \(T\).

On \(H_\pm\setminus\widetilde H_\pm\), select one realizing cluster
per block and one vertex per far requirement in it. Some block's
selected vertices belong to two distinct outside components.
A joining path between those components uses an edge of the inner
box, so each component crosses the annulus from \(v\) to \(d_0N\).
Their crossings are disconnected in the annulus. A separating dual
crossing is therefore necessary. Its probability is at most
\(C(v/(d_0N))^c\), by RSW circuits on successive scales. FKG with
the increasing event \(H_\pm\) bounds the relative loss by this same
quantity.

Put \(X=\one\{x\leftrightarrow\partial\Lambda_{u'}(x)\}\).
The difference between \(\widetilde H_+\) and the event
\(\{X=1\}\cap\widetilde H_-\) similarly costs a dual crossing,
now from scale \(u\) to \(u'\). In the difference, a cluster from \(x\)
and another cluster meeting the disc both cross this annulus.
FKG again bounds the relative loss by \(C(u/u')^c\).
By Lemma~\ref{lem:ratio} and its outside-weight conclusion,
\[
 \E_{\FK}[X\one_{\widetilde H_-}]
  =(1+O((u'/v)^c))\theta_k\FK(\widetilde H_-).
\]
Here the target is a union of outside clusters, and
\(v-1\ge Ku'\) holds by taking \((r/d_0)^{1/3}\le 1/(2K)\).
Combining the estimates and multiplying over \(k\) proves the first
claim. For a deterministic target \(\Z^2\setminus B_{RN}(0)\) there
is no outside-block condition and no first loss. The second loss
only uses \(D_N(0,r_j)\subset\Lambda_u\). Applying the deterministic
target version of the ratio estimate gives \eqref{eq:replace-arm}
with the same \(u'\), including for unequal radii.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fk}]
The matching and truncation argument in Section~\ref{sec:loops} gives
convergence of the expected number of types realizing all block
requirements. The lattice law is self-dual up to a shift by
\((1/2,1/2)\) (duality with the critical value and uniqueness
\cite[Theorem~6.13]{grimmett-2006}). Dual events are thus squeezed
between primal events with radii changed by a lattice unit.
Continuity of the continuum expectation in the radii follows from
the finite-count argument and the absence of deterministic tangencies.
The squeeze gives
\begin{equation}\label{eq:fixed-ball}
 \FK(Y_N(Q;r,y))\to Y_Q(r;z),\qquad A_N(r)\to p(r)
\end{equation}
for centres \(y_j/N\to z_j\). The second claim uses the additional
loop reach test with a radius change of order one mesh.
The functions are positive for fixed positive radii in their range:
RSW and FKG join the discs to macroscopic circuits and those circuits
to one another, or to the one-arm outer boundary.

By Lemma~\ref{lem:factor} the normalized lattice probabilities are
\[
 (1+O((\max_j s_j\rho/d_0)^c))
   \frac{\FK(Y_N(Q;s_\bullet\rho,x))}{\prod_j A_N(s_j\rho)} .
\]
At one fixed small \(\rho\) the limiting ratio is positive and finite.
For every smaller \(\rho\) this formula brackets the limsup and
liminf with relative errors tending to zero. It gives convergence and
\eqref{eq:disc-limit}. To see uniformity, moving all centres by at most
\(\delta\) sandwiches each event between those at the new centres
with radii shifted by \(\pm 2\delta\), including the lattice
approximation for large \(N\). The same comparison gives joint
continuity of the continuum expectation in centres and radii from
its continuity at fixed centres in the radii. Cover a compact
configuration set by finitely many \(\delta\)-balls and apply
\eqref{eq:fixed-ball} at their centres with the enlarged and reduced
radii. Uniform continuity there yields uniform convergence at fixed
\(\rho\) as \(\delta\downarrow0\). A single fixed small \(\rho\) bounds
the normalized lattice probabilities uniformly, and hence bounds the
continuum ratio at all sufficiently small \(\rho\) by the same
bracketing. Letting \(\rho\downarrow0\) gives uniform convergence of
both limits.

The exponent computation of Section~\ref{sec:exponent} gives
\(p(s\rho)/p(\rho)\to s^{\xi_*}\). By Proposition~\ref{prop:transport},
the number of types realizing the blocks is preserved when the
ensemble and test discs are transported together. With
\(s_j=|\varphi'(z_j)|\), the images of the discs of radius \(\rho\) are
sandwiched between discs centred at \(\varphi(z_j)\) of radii
\((1\pm\delta)s_j\rho\) for \(\rho\) small. Apply
\eqref{eq:disc-limit} and regular variation to the two bounds and
then let \(\delta\downarrow0\). This gives the Möbius rule.
The proof in Section~\ref{sec:exponent} first uses this argument
with an unidentified index, so the calculation is not circular.

The events \(G_N(\Pi)\) partition the configurations that induce a
marked partition, and \(C_N(Q)=\bigsqcup_{\Pi\ge Q}G_N(\Pi)\).
Inverting the triangular incidence matrix proves
\eqref{eq:inversion}. For \(\Pi\in\calP_n^*\) every coarser
partition still lies in \(\calP_n^*\). The resulting limit is
nonnegative as a limit of probabilities, and transforms with the
common factor. The all-connected event is included in every
\(C_N(Q)\). If \(T\) is nonempty, the lattice event inducing
\(\Pi|_T\) differs from \(G_N(\Pi)\) only when a singleton connects
to another marked point. In such a case every index of \(T\) and
at least one further index has a connection to another index among
this enlarged set. The multi-point arm bound
of Lemma~\ref{lem:multipoint} bounds the error by
\(O(\arms(N)^{|T|+1})\) on separated configurations. When \(T\) is
empty, a union bound on pair connections gives the conclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spin}]
Given the FK configuration, the uniform mark of each cluster yields
zero unless the charges on that cluster sum to zero modulo three.
Let \(\calN(k)\) be the partitions with neutral charge on each block.
Then
\[
 \Big\langle\prod_j\sigma_{x_j}^{k_j}\Big\rangle
 =\sum_{\Pi\in\calN(k)}\FK(G_N(\Pi)),\qquad
 S_k=\sum_{\Pi\in\calN(k)}P_\Pi.
\]
The lattice decomposition is the Edwards--Sokal connectivity
expansion, used for Potts spins by Delfino and Viti
\cite[Section~2.2, (14)--(15)]{delfino-viti-2011}.
Each charge is nonzero, so \(\calN(k)\subset\calP_n^*\). If the total
charge is neutral, the all-connected contribution gives \(S_k\ge P_n\).
Otherwise \(\calN(k)\) is empty. Formula \eqref{eq:inversion} also
expresses \(S_k\) as an integer linear combination of the increasing
connection limits. For example
\[
 S_{(1,1,2,2)}
 =P_{C(13\mid24)}+P_{C(14\mid23)}-P_4.
\]
For \(q=3\) the exponent is \(\xi_*=2/15\) and the two-point form
follows from the Möbius rule and positivity.
\end{proof}

\section{The exponent from gasket content}
\label{sec:exponent}

\begin{proposition}[One-arm constants and the three-point ratio]\label{prop:exponent}
For \(1\le q<4\) there is \(\ell\in(0,\infty)\) such that
\[
 p(\rho)\sim\ell\rho^{\xi_*},\qquad
 \lim_{N\to\infty}\frac{\arms(rN)}{\arms(N)}=r^{-\xi_*}\quad(r>0).
\]
The convergence \(p(s\rho)/p(\rho)\to s^{\xi_*}\) is locally uniform
in \(s>0\). The two- and three-point all-connected functions are
\[
 P_2=C_2|z_1-z_2|^{-2\xi_*},\qquad
 P_3=C_3\prod_{i<j}|z_i-z_j|^{-\xi_*},
 \qquad \frac{C_3}{C_2^{3/2}}=\sqrt 2\,R^{\mathrm{cluster}}(\kappa).
\]
Here \(C_2,C_3>0\) and \(R^{\mathrm{cluster}}\) is the CLE structure
constant of \cite[(1.7), Theorem~1.4]{acs-2021}, equal to
\(C_b^{\mathrm{ImDOZZ}}(a,a,a)\) for \(b=2/\sqrt\kappa\) and
\(a=1/(4b)-b/2\).
\end{proposition}

The ratio is the lattice connectivity constant proposed by Delfino
and Viti \cite{delfino-viti-2011}. Ang, Cai, Sun and Wu evaluate the
continuum cluster constant and explain the predicted relation to the
lattice ratio \cite[p.~5]{acs-2021}. Sharp one-arm asymptotics in the
\(\kappa=6\) case also follow from
\cite[Corollary~2.12]{dmmy-2026}. The lattice one-arm probability
is comparable to \(R^{-\xi_*}\) by \cite[Lemma~5.4]{fk-occupation}.
Here the gasket comparison gives \(\xi_*\) independently and also
gives the sharp continuum normalization and the lattice ratio.

First, \eqref{eq:replace-arm} for the same disc at outer radii \(r,1\)
cancels the local factor. The numerator disc-arm probability tends
to \(p(\rho/r)\) by \eqref{eq:fixed-ball} and scale invariance. At a
fixed small \(\rho\), the limiting disc ratio is positive and finite.
The relative bracketing as \(\rho\downarrow0\) therefore gives
\[
 \tau(r)=\lim_N\arms(rN)/\arms(N)
       =\lim_{\rho\downarrow0}p(\rho/r)/p(\rho).
\]
The limit in \(N\) also holds for real scales tending to infinity,
by monotone bracketing with outer ratios \(r\pm\delta\) at continuity
points of the monotone function \(\tau\). Alternatively the same
disc-arm proof works with real \(N\), since the matching limit holds
along every mesh sequence. Consequently \(\tau(rs)=\tau(r)\tau(s)\).
Monotonicity and positivity give \(\tau(r)=r^{-\scal}\).
The a priori bounds and quasi-multiplicativity of
\cite[Propositions~2.2--2.3]{duminil-copin-manolescu-2022}
give \(\scal\in[c,1/2-c]\). Thus \(p(s\rho)/p(\rho)\to s^{\scal}\),
locally uniformly by monotonicity. The argument of
Theorem~\ref{thm:fk} already gives covariance with \(\scal\) and the
two- and three-point forms with that exponent.

For a component \(V\) of \(\Int L\) use the outermost gasket of the
nested CLE in \(V\) and its Miller--Schoug measure \cite{miller-schoug} \(\mu_V\).
In the notation of \eqref{eq:gasket}, \(K(L)\cap V\) is precisely
this gasket inside \(V\). To see this, use the decomposition of
\cite[Lemma~2.9]{gmq-2021}. Every loop is selectable by a countable
family of stopping rules on rational-target branches. Fix the branch
to a rational \(z\), stop at the first loop completion with the branch
tip in a rational-radius disc about \(z\), and take its \(k\)-th
later completion. The branch runs from infinity to \(z\); its loop
completion times are discrete and bi-infinite. Each completion is
captured by some radius and \(k\ge0\).
Conditional on the selected loop and the exterior, the bounded
complementary components have independent nested CLEs. A loop in
such a component \(U\) has its winding interior inside \(U\).
Indeed a Riemann map from the disc extends continuously to its
boundary by the local connectivity of complementary boundaries of
the continuous loop trace \cite{pommerenke}. The image of a disc
loop has zero winding outside \(\overline U\) by contraction. At a
boundary point off its image, radial contraction avoids that point
because all its preimages are on the unit circle, outside the
disc-loop trace. Thus the children with trace points in \(V\) are
exactly the outermost loops of the nested CLE in \(V\). Removing their
interiors and taking relative closure gives the asserted gasket.

Set \(\mu_L=\sum_V\mu_V|_V\), so it gives zero mass to \(L\).
Use the normalization of \cite[(5.1)--(5.2)]{acs-2021}; the ball-content
constant \(c_*\) below incorporates any deterministic change of
measure normalization. For a set \(A\), put
\[
 \mathcal M_\rho(A)=\rho^{-\xi_*}\operatorname{Leb}
          \{w:\dist(w,A)<\rho\}.
\]

\begin{lemma}[Content off the selecting loop]\label{lem:content}
Almost surely for every loop \(L\), closed dyadic square \(Q\) and
\(\eta>0\),
\begin{align*}
 \liminf_{\rho\downarrow0}\mathcal M_\rho(K(L)\cap Q)
   &\ge c_*\mu_L(Q),\\
 \limsup_{\rho\downarrow0}\mathcal M_\rho(\bK(L)\cap Q\cap\{\dist(\cdot,L)\ge\eta\})
   &\le c_*\mu_L(Q\cap\{\dist(\cdot,L)\ge\eta/2\})<\infty .
\end{align*}
\end{lemma}

\begin{proof}
In each component \(V\) of \(\Int L\), apply Miller--Yuan's
ball-neighbourhood theorem on squares compactly contained in \(V\)
\cite[Theorem~1.2, scheme (iii), and p.~28]{miller-yuan-2026}.
The limit holds for continuous \(\rho\downarrow0\) and the measure
of each grid line is zero on compact subsets of \(V\)
\cite[Proposition~1.4]{miller-yuan-2026}, since \(d>1\).
The countable loop selection and countability of components and
dyadic squares give a simultaneous event.

Fix a tiling of \(Q\) by squares of mesh less than \(\eta/(2\sqrt2)\).
Only finitely many components contain a point of \(Q\) at distance
at least \(\eta/2\) from \(L\), by packing disjoint discs of radius
\(\eta/2\). A tile meeting the set in the upper bound lies within
one component of \(\Int L\) and at distance at least \(\eta/2\) from
\(L\). Sum the content bound on such tiles. Their boundaries carry
zero measure and their union has finite measure by local finiteness
in those components.

For the lower bound take tiles lying wholly in \(\Int L\) at distance
at least \(\eta\) from \(L\). Neighbourhoods of parts in different
components are disjoint for \(\rho<\eta/2\). Within each component,
possible overlaps for neighbouring tiles lie in \(\rho\)-neighbourhoods
of gasket points within \(2\rho\) of a grid edge. Cover this strip
inside each tile by subtiles of a fixed finer mesh, take
\(\rho\downarrow0\), then send that finer mesh to zero. The upper
bound from summing their contents tends to zero by the zero grid
mass. Thus the finite sum of tile masses bounds the liminf below.
Refine the tiling of \(Q\) and let \(\eta\downarrow0\), using monotone
convergence off \(L\) and \(\mu_L(L)=0\).
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:exponent}]
Take \(n=2\) or \(3\) and closed dyadic squares \(Q_1,\ldots,Q_n\)
with strictly positive mutual distance. Write \(X_\rho\) for
\(\sum_L\prod_i\mathcal M_\rho(\bK(L)\cap Q_i)\), and
\(X_\rho^\eta\) for the same quantity with each set restricted to
distance at least \(\eta\) from \(L\). Put \(X=\sum_L\prod_i\mu_L(Q_i)\),
and \(b(\rho)=p(\rho)\rho^{-\xi_*}\).
The contributing loops have diameter bounded below. Those meeting
a compact disc containing all the squares are finite, and at most
one other loop can contribute, by the innermost enclosure argument.
Lemma~\ref{lem:content} gives
\[
 \liminf X_\rho\ge c_*^n X,\qquad
 \limsup X_\rho^\eta\le c_*^n
   \sum_L\prod_i\mu_L(Q_i\cap\{\dist(\cdot,L)\ge\eta/2\})\le c_*^n X.
\]
The middle sum is finite for each \(\eta>0\).

Here are the corresponding expectation bounds. All integration
variables range over separated compact squares or their small
enlargements. In lattice and continuum, the excess of the number of
hitting clusters over the number of types represented is negligible
by the multiplicity estimate of Lemma~\ref{lem:multiple}. In
particular \(\E M_\rho(z)/p(\rho)^n\to 2P_n(z)\) uniformly, where
\(M_\rho\) counts all loops hitting the \(n\) discs. In the expression
for \(X_\rho\), replacing integration over centres whose \(\rho\)-disc
hits \(\bK(L)\cap Q_i\) by integration over centres in \(Q_i\) whose
disc hits \(\bK(L)\) costs only boundary strips of width \(\rho\).
The uniform bound on \(\E M_\rho/p(\rho)^n\) makes this error
\(O(\rho)\). Consequently
\[
 \E[b(\rho)^{-n}X_\rho]\longrightarrow I_n=
             \int_{\prod_i Q_i}2P_n(z)\dd z\in(0,\infty).
\]
For the removed part \(X_\rho-X_\rho^\eta\), expand the difference of
products. In one of the factors the selecting loop comes within
\(2\eta\) of the disc centre when \(\rho\le\eta\). The last bound of
Lemma~\ref{lem:multiple} and the same uniform bound give
\[
 0\le\E[b(\rho)^{-n}(X_\rho-X_\rho^\eta)]
    \le C\bigl(\eta^c+\rho^c\log(1/\rho)\bigr).
\]
Finally \(b(\rho)^{-n}X_\rho\) is bounded in \(L^2\). Indeed it is
bounded by the product, over \(i\), of the integrals of the loop
counts over \(Q_i^{+\rho}\), each divided by \(p(\rho)\), with the
fixed positive diameter cutoff. Use Hölder's inequality and the
\(2n\)-th moment estimate of Lemma~\ref{lem:loop-moments}.

By the full-plane interpretation of the measure in
\cite[(1.6), (5.2)]{acs-2021}, and Tonelli's theorem,
\[
 J_n:=\E X=\int_{\prod_i Q_i}G_n^{\mathrm{cluster}}(z)\dd z\in(0,\infty).
\]
This measure on a cluster is the sum of the outermost-gasket
measures in its interior components. The positivity and finiteness
follow from the explicit two- and three-point constants on p.~34 of
\cite{acs-2021} and the separated squares.

If \(b(\rho)\) tended to infinity on a subsequence, the far part
\(b(\rho)^{-n}X_\rho^\eta\) would tend to zero there, almost surely
and in expectation by uniform integrability. The removed-part
bound, then \(\eta\downarrow0\), contradicts \(I_n>0\).
If \(b(\rho)\) tended to zero on a subsequence, Fatou's lemma applied
to \(X_\rho\) would contradict \(J_n>0\). On any subsequence with
\(b(\rho)\to b_0\in(0,\infty)\), Fatou on the full part gives
\(I_n\ge(c_*/b_0)^nJ_n\). Reverse Fatou using uniform integrability
on the far part, and the bound on the removed part as
\(\eta\downarrow0\), give the reverse inequality. This fixes
\(b_0=\ell=c_*(J_n/I_n)^{1/n}\) and proves convergence of \(b(\rho)\).
Comparing with the previously obtained regular variation identifies
\(\scal=\xi_*\).

Shrinking the separated dyadic squares and using continuity off
the diagonals now gives
\(2P_n=(c_*/\ell)^nG_n^{\mathrm{cluster}}\), for \(n=2,3\).
Both identities have the same \(\ell\) because the defining
\(p(\rho)\) is independent of \(n\). The Möbius forms follow by
two- and three-transitivity, and taking their ratio gives
\(C_3/C_2^{3/2}=\sqrt2\,R^{\mathrm{cluster}}(\kappa)\).
At \(q=3\) the lattice Edwards--Sokal identity turns this into the
limit of the triple-spin correlation divided by the geometric
mean of the three pair correlations with opposite charges.
\end{proof}

\section{Ball averages and field convergence}
\label{sec:field}

Following the cluster approximation strategy of
\cite[Section~2]{cgn-2015}, we approximate the field in \(L^2\)
by macroscopic cluster weights. Here each weight is an integral
of disc hits. Use cutoffs \(\rho,\eps>0\) for the ball radius and cluster diameter.
With the Edwards--Sokal marks \(U_C=\e^{s_C}\), define
\begin{align}
 \Psi_N^{\rho,\eps}(f)
  &=\frac1{A_N(\rho)}\sum_{C:\dia C\ge\eps N} U_C
       \int f(w)\one\{C\cap D_N(Nw,\rho)\ne\varnothing\}\dd w,
       \label{eq:lattice-proxy}\\
 \Psi^{\rho,\eps}(f)
  &=\frac1{p(\rho)}\sum_{L\,\mathrm{primal}:\dia L\ge\eps} U_L
       \int f(w)\one\{\bK(L)\cap B_\rho(w)\ne\varnothing\}\dd w .
       \label{eq:cle-proxy}
\end{align}
The lattice sum is over primal clusters. Both formulas apply to
continuous compactly supported tests. Marks have mean zero and unit
second moment, so conditional variances are sums of squared weights.

\begin{lemma}[Coupled proxies]\label{lem:proxy-convergence}
For any finite choice of \(f,\rho,\eps\), the lattice proxies converge
jointly in law to \eqref{eq:cle-proxy} with a uniform proper colouring
and independent uniform marks.
\end{lemma}

\begin{proof}
Select the innermost loop enclosing \(\overline B_1(0)\). It exists by
the outward-chain argument, and no loop has distance exactly one from
zero. Enclosure is stable for matched loops even if the disc centre
moves by \(o(1)\). A smaller enclosing discrete loop along a subsequence
stays in the compact region enclosed by the matched reference loop
and has diameter at least two. A further subsequence gives a matched
continuum loop strictly below the selected loop and still enclosing
the disc, a contradiction. Thus the discrete reference eventually
matches the continuum selection.

Include the reference type when coupling any convergent subsequence of
the joint laws. Translating the dual configuration by \(-(1/2,1/2)\)
gives the original law with every type flipped. The shifted reference
disc selects the same loop eventually. The limiting reference type
therefore has a fair conditional law given \(\Gamma\). Relative types
stabilize along the finite tree paths. Assign each matched cluster the
independent uniform label of its continuum partner, and label the other
clusters independently. Injectivity preserves the lattice mark law.

Only finitely many loops of diameter at least \(\eps\) have augmented
gaskets meeting \(K'=(\supp f)^{+\rho}\). Each connected component of
\(K'\) contains a disc of radius \(\rho\), so there are finitely many
components. A contributing loop that avoids \(K'\) is innermost among
loops enclosing some component it contributes to. Other contributing
loops meet \(K'\) and are finite by local finiteness. Discrete contributors
outside a large matching window have probability \(O(R^{-c})\).
Inside the window the diameter cutoffs stabilize, and by Fubini the
disc-hit tests stabilize almost surely for almost every \(w\).
Dominated convergence of the truncated integrals, \eqref{eq:fixed-ball},
and then \(R\to\infty\) give the joint convergence. The identified
coloured law is independent of the subsequence.
\end{proof}

\begin{lemma}[Lattice proxy error]\label{lem:proxy-error}
Put \(\Delta(\rho,\eps;f)=\limsup_N\E|\Phi_N(f)-\Psi_N^{\rho,\eps}(f)|^2\).
There is \(c>0\) such that for \(f\in C_c(\C;\C)\) and \(0<\eps\le1\),
\[
 \limsup_{\rho\downarrow0}\Delta(\rho,\eps;f)\le C_f\eps^{1+2c}.
\]
\end{lemma}

\begin{proof}
Use real tests and expand the squared error conditionally on the FK
configuration. The small-cluster term is the lattice second moment
restricted to pairs in a cluster of diameter \(<\eps N\).
The large-cluster term has three kernels with coefficients \(1,-2,1\):
\begin{align*}
 &\frac{\FK(x\leftrightarrow y,\ \dia C(x)\ge\eps N)}{\arms(N)^2},\\
 &\frac{\FK(x\leftrightarrow D_N(Nw,\rho),\ \dia C(x)\ge\eps N)}
        {\arms(N)A_N(\rho)},\\
 &\frac{\E_{\FK}\#\{C:\dia C\ge\eps N,\ C\text{ meets both discs}\}}{A_N(\rho)^2}.
\end{align*}
Read lattice sums weighted by \(N^{-2}\) as integrals over cells
\(x=\lfloor Nz\rfloor\), with the corresponding piecewise constant
test weight.

For pair separation at least \(\eta=2\eps\) the diameter restrictions
are automatic for small \(\rho\) and large \(N\). The vertex kernel
converges to \(P_2\). In the mixed kernel, replace the marked vertex
by a disc using the first-step version of Lemma~\ref{lem:factor}
at \(d_0=\eps/3\) and cancel the local factor by \eqref{eq:replace-arm}.
The result is the two-disc probability divided by \(A_N(\rho)^2\)
up to relative error \(O((\rho/\eps)^c)\). The count kernel is the same
up to \(O((\rho/\eps)^c\log(1/\rho))\), by Lemma~\ref{lem:multiple}.
Both statements permit real centres for the unreplaced discs.
At fixed \(\rho\) the two-disc ratio tends to \(Y_{\widehat1}/p(\rho)^2\)
by \eqref{eq:fixed-ball}; the kernels are uniformly bounded on the far
region of the support by Lemma~\ref{lem:lattice-bounds}. Now
\eqref{eq:disc-limit} gives the same limit \(P_2\) as \(\rho\downarrow0\)
and the coefficients cancel.

In the near vertex kernel and the small-cluster term the diagonal
cost is at most \(C_f N^{-2}\arms(N)^{-2}\), which tends to zero.
Off the diagonal
Lemma~\ref{lem:lattice-bounds} bounds the kernels by a constant
times the radial power \(r^{-1+2c}\), which sums to \(C_f\eta^{1+2c}\).
The mixed and count kernels have that same integrated bound for
separation from \(100\rho\) to \(\eta\), by applying the estimates
with disc-containing boxes of radius \(\rho N+1\). The sup-distance
of the rounded centres is at least the Euclidean distance divided
by \(\sqrt2\), up to a bounded lattice error. Below \(100\rho\) the mixed
kernel is bounded by \(C\eps^{-1/2}/A_N(\rho)\), since the marked vertex
has an \(\eps N\)-scale arm. The one-disc crossing-cluster estimate
at radius of order \(\eps N\) gives the same bound for the count
kernel. The area is \(O(\rho^2)\), so these terms contribute
\(O_f(\eps^{-1/2}\rho^{3/2+c})\) by the lower bound on \(A_N(\rho)\).
Let \(N\to\infty\), then \(\rho\downarrow0\).
\end{proof}

\begin{proof}[Convergence and moments in Theorem~\ref{thm:field}]
Joint convergence of fixed proxies and Fatou's lemma give
\[
 \E|\Psi^{\rho,\eps}(f)-\Psi^{\rho',\eps'}(f)|^2
 \le 2\Delta(\rho,\eps;f)+2\Delta(\rho',\eps';f).
\]
Choose \(\eps_j\downarrow0\) and \(\rho_j\) sufficiently small that
\(\Delta(\rho_j,\eps_j;f)\to0\). The proxies are Cauchy in \(L^2\) and
interleaving any two such sequences gives the same limit \(\Psi(f)\).
In particular,
\begin{equation}\label{eq:continuum-error}
 \E|\Psi^{\rho,\eps}(f)-\Psi(f)|^2\le2\Delta(\rho,\eps;f).
\end{equation}
A common sequence works for finitely or countably many tests by a
diagonal choice. Linearity follows from a common sequence on each
linear relation. To see finite-dimensional convergence, test a finite
vector against bounded Lipschitz functions and insert fixed proxies
between the lattice fields and \(\Psi\). Bound both approximation
errors by the respective \(L^2\) norms and use joint convergence of
the fixed proxies before sending the cutoffs to zero.

For each cutoff \(\chi\) supported in a square embedded in a torus,
the Fourier coefficients of \(\chi\Phi_N\) have squared expectations
bounded by \(C_\chi\), uniformly in frequency. This follows by taking
absolute values in the double sum given by the Edwards--Sokal
two-point formula and using the summable near bound, including
\(N^{-2}\arms(N)^{-2}=O(N^{-1-2c})\). Summing the Fourier weights
bounds the expected squared \(H^{-s_0}\) norm for \(s_0>1\).
For \(1<s_0<s\) use the compact inclusion into \(H^{-s}\).
An exhaustion by cutoffs proves tightness in \(H^{-s}_{\mathrm{loc}}\):
choose compact sets for each cutoff with summable failure probabilities
and use diagonal compactness. Point masses are in this local space
for \(s>1\). Evaluations on a countable dense family of smooth tests
determine the Borel law on this separable space, so all subsequential
limits agree. On the proxy space the countable vector of limits
thus defines a random distribution, with evaluations \(\Phi(f)=\Psi(f)\).

For a mixed moment of order \(M=m+m'\), expand the lattice sums.
At distinct sites Edwards--Sokal bounds the absolute correlation by
the event that each marked site shares a cluster with another.
Lemma~\ref{lem:multipoint} dominates the normalized integrand by
a product of nearest-neighbour powers with exponents \(1/2-c\).
On distinct lattice cells the lattice powers are bounded by a
constant times the corresponding continuum powers: each distance
changes by \(O(N^{-1})\) and distinct lattice sites are at least
\(N^{-1}\) apart. The product is integrable on compact sets.
Dominated convergence and Theorem~\ref{thm:spin} yield the stated
integral from these terms.

For a coincidence partition with \(M'<M\) distinct sites, merge
charges modulo three within each class. Suppose there are \(b\)
neutral sites and \(a=M'-b\) charged sites. Summing the charged
positions costs \(O(N^{2a}\arms(N)^a)\) by the same cluster-sharing
bound and its integrability. For \(a=1\) the expectation is zero
and for \(a=0\) there is no charged factor. The other positions
cost at most \(O(N^{2b})\). Since \(b\le M-M'\), after normalization
the total is at most
\[
 C N^{-2(M-M')}\arms(N)^{-(M-a)}
 \le C (N\arms(N))^{-2(M-M')}\longrightarrow0 .
\]
The same bounds at higher orders imply uniform integrability, by
Hölder for mixed tests. Thus these integrals are the mixed moments of
\(\Phi\). Charge neutrality gives the stated vanishing. The two-point
formula yields the second moment, which is positive for nonzero
\(f\) since the Fourier transform of \(|z|^{-4/15}\) is a positive
constant times \(|k|^{-2+4/15}\). Multiplying all marks by \(\e\)
or conjugating them preserves the proxy law, and hence the field law.
\end{proof}

\subsection{Changing radii under Möbius maps}

Fix a compact set \(K_0\), real continuous tests \(h_i\) supported in
\(K_0\), continuous radius factors \(r_i:K_0\to[r_-,r_+]\) with
\(0<r_-\le r_+<\infty\), and real coefficients \(b_i\). Set
\begin{align*}
 J_L&=\frac1{p(\rho)}\sum_i b_i\int h_i(w)
       \one\{\bK(L)\cap B_{r_i(w)\rho}(w)\ne\varnothing\}\dd w,\\
 H&=\sum_i b_i h_i r_i^{\xi_*},\qquad M=\sum_i|b_i|\|h_i\|_\infty .
\end{align*}
Let \(\calB\) be a measurable collection determined by the uncoloured
ensemble. For loops hitting a fixed neighbourhood of \(K_0\), suppose
\(\{\dia L\ge\eps_2\}\subset\calB\subset\{\dia L\ge\eps_1\}\),
where \(0<\eps_1\le\eps_2\le1\). Then
\begin{equation}\label{eq:variable}
 \limsup_{\rho\downarrow0}
 \left|\E\sum_{L\in\calB,\,\mathrm{primal}}J_L^2
       -\iint H(w)H(w')P_2(w,w')\dd w\dd w'\right|
 \le C M^2\eps_2^{1+2c}.
\end{equation}
If instead contributing loops in \(\calB\) have diameters in
\([\eps_1,\eps_2)\), then \(\limsup_{\rho\downarrow0}\E\sum_{L\in\calB}
J_L^2\le C M^2\eps_2^{1+2c}\).

Expand the square and use the conditional primal probability one
half. For \(|w-w'|\ge3\eps_2\) a loop hitting both discs is included
in \(\calB\) for \(\rho\) small. By Lemma~\ref{lem:multiple} for unequal
radii, the expected number of primal loops hitting both discs equals
the one-type hit probability up to relative error vanishing as
\(\rho\downarrow0\). After division by \(p(\rho)^2\) its pointwise
limit is \(r_i(w)^{\xi_*}r_j(w')^{\xi_*}P_2(w,w')\) for terms \(i,j\),
by \eqref{eq:disc-limit} and regular variation. The first bound of
Lemma~\ref{lem:cle-bounds} dominates this on the compact far region.
Within separation \(3\eps_2\) the first two estimates in
Lemma~\ref{lem:cle-bounds}, splitting at \(200r_+\rho\), bound the
integral by \(CM^2(\eps_2^{1+2c}+\eps_1^{-1/2}\rho^{3/2+c})\).
Here \(p(\rho)\ge c\rho^{1/2-c}\).
The \(P_2\) kernel obeys the same integrated near bound since
\(2\xi_*\le1-2c\). For the narrow diameter range only this near
region contributes. This proves both estimates.

\begin{proof}[Möbius covariance in Theorem~\ref{thm:field}]
Let \(f\in\mathcal D_\varphi\) be real and write
\(K_0=\varphi^{-1}(\supp f)\), \(g=(f\circ\varphi)|\varphi'|^2\),
\(r(w)=|\varphi'(w)|^{-1}\). On a neighbourhood of \(K_0\) away from
the pole, \(r\) has positive upper and lower bounds. Transport
the marked ensemble by Proposition~\ref{prop:transport}. In the
original variables its proxy for \(f\) now has test \(g\), sets
\(\varphi^{-1}(B_\rho(\varphi(w)))\), and diameter cutoff
\(\dia\varphi(\bK(L))\ge\eps\).
For small \(\rho\) the sets are sandwiched between discs of radii
\((1\pm\delta)r(w)\rho\), uniformly in \(w\in K_0\).
For relevant loops the new diameter cutoff lies between the
cutoffs at \(\eps_1=\eps/(2C_\varphi)\) and
\(\eps_2=3C_\varphi\eps\). Indeed a sufficiently small set hitting
the neighbourhood of \(K_0\) lies where \(\varphi\) is
\(C_\varphi\)-Lipschitz. Conversely, if its image is small, the inverse
map is \(C_\varphi\)-Lipschitz on a small disc around a point near
\(\varphi(K_0)\). Use \(\dia\bK(L)=\dia L\). The symmetric
difference of cutoffs lies in the narrow diameter range.

Use the same marks to compare this proxy with the fixed-radius
proxy for \(g r^{\xi_*}\). Conditional orthogonality reduces the
error to squared coefficient differences. On the common cutoffs,
replacing the inverse-image sets by the smaller comparison discs
costs at most the difference between the two disc integrals with
weight \(|g|\). Its effective test in \eqref{eq:variable} is
\(|g|r^{\xi_*}((1+\delta)^{\xi_*}-(1-\delta)^{\xi_*})\).
The difference between the smaller-disc proxy and the constant-radius
proxy has effective test \(g r^{\xi_*}((1-\delta)^{\xi_*}-1)\).
For the terms in only one diameter cutoff use the narrow-diameter
bound, replacing the inverse-image set by its containing disc
and the weight by its absolute value. Thus the limsup of the
squared discrepancy is \(O_{f,\varphi}(\delta^2+\eps^{1+2c})\).
Let \(\delta\downarrow0\) and then take diameters and radii along
a common sequence approximating the two limiting fields in \(L^2\).
The transported marked ensemble has the original law, and
\(g r^{\xi_*}=(f\circ\varphi)|\varphi'|^{2-\xi_*}\). This yields
the claimed law jointly for finitely many real tests, and then for
complex tests by linearity. Similarities give the stated invariance
and scaling rules.
\end{proof}

\section{Identification of the cluster weights}
\label{sec:representation}

\begin{proof}[Proof of Theorem~\ref{thm:rep}]
First take \(f\ge0\) continuous with compact support, and for \(\eps>0\)
let \(\calL_\eps\) be the loops of diameter at least \(\eps\) whose
augmented gasket meets \((\supp f)^{+1}\). This set is finite almost
surely by the argument of Lemma~\ref{lem:proxy-convergence}.
Set
\[
 F_L(\rho)=\frac1{p(\rho)}\int f(w)
    \one\{\bK(L)\cap B_\rho(w)\ne\varnothing\}\dd w,
 \qquad T_L=\frac{c_*}{\ell}\mu_L(f).
\]
Split \(F_L\) into \(F_L^{\mathrm{far},\eta}\) and
\(F_L^{\mathrm{near},\eta}\) according to whether
\(\dist(w,L)\ge\eta\) or \(<\eta\).
We claim
\begin{equation}\label{eq:weight-lim}
 \liminf_{\rho\downarrow0}F_L(\rho)\ge T_L,\qquad
 \limsup_{\rho\downarrow0}F_L^{\mathrm{far},\eta}(\rho)
 \le (c_*/\ell)\mu_L(f\one_{\{\dist(\cdot,L)\ge\eta/4\}}).
\end{equation}

For the upper bound, a counted point is within \(\rho\le\eta/2\)
of \(\bK(L)\cap\{\dist(\cdot,L)\ge\eta/2\}\).
Cover \((\supp f)^{+1}\) by level-\(j\) closed dyadic squares \(Q\)
and put \(M_Q=\max_{Q^{+2^{-j}}} f\). For \(\rho\le2^{-j}\),
subadditivity bounds the integral by
\[
 \frac{\rho^{\xi_*}}{p(\rho)}\sum_Q M_Q
 \mathcal M_\rho(\bK(L)\cap Q\cap\{\dist(\cdot,L)\ge\eta/2\}).
\]
Lemma~\ref{lem:content} and Proposition~\ref{prop:exponent} give
the upper limit \((c_*/\ell)\sum_Q M_Q\mu_L(Q\cap
\{\dist(\cdot,L)\ge\eta/4\})\). The measures in this sum are finite,
give zero mass to the grid lines, and lie within finitely many
interior components away from \(L\). Uniform continuity of \(f\)
gives the second inequality in \eqref{eq:weight-lim} as \(j\to\infty\).

For the lower bound use the level-\(j\) squares meeting \(\supp f\)
and entirely at distance at least \(\eta\) from \(L\). Put
\(m_Q=\min_{Q^{+2^{-j}}}f\) and
\(A_Q=\{w:\dist(w,\bK(L)\cap Q)<\rho\}\).
The integral is at least \(\sum_Q m_Q\operatorname{Leb}(A_Q)\)
minus \(\|f\|_\infty\) times the sum of pairwise overlaps.
For sufficiently small \(\rho\) only adjacent squares can overlap.
An overlap is within \(\rho\) of a gasket point in one square at
distance at most \(2\rho\) from its boundary. For fixed \(j'>j\)
and \(2\rho\le2^{-j'}\), cover these boundary strips inside
each \(Q\) by the level-\(j'\) subsquares that meet its boundary.
Divide by \(p(\rho)\) and let \(\rho\downarrow0\).
The lower part of Lemma~\ref{lem:content} bounds each main term
below by \((c_*/\ell)m_Q\mu_L(Q)\), since \(K(L)\subset\bK(L)\).
The upper part of the lemma bounds the overlap errors by a
constant times the gasket mass in those subtiles, since the
original squares are at distance at least \(\eta\) from \(L\).
These masses vanish as \(j'\to\infty\) by the zero grid mass.
Letting \(j\to\infty\) bounds the liminf below by
\((c_*/\ell)\mu_L(f\one_{\{\dist(\cdot,L)\ge2\eta\}})\).
Monotone convergence as \(\eta\downarrow0\) proves the claim.

The last part of Lemma~\ref{lem:cle-bounds} controls the discarded
weights. For \(\rho\le\eta\le\eps/256\),
\[
 \E\sum_{L\in\calL_\eps} F_L^{\mathrm{near},\eta}(\rho)
 \le C \|f\|_1 \eps^{-1/2}
  \bigl[(\eta/\eps)^c+\log(1/\rho)(\rho/\eps)^c\bigr].
\]
Also \(\E\sum_{L\in\calL_\eps} F_L(\rho)^2\) stays bounded for
small \(\rho\) by \eqref{eq:variable} at equal diameter cutoffs and
summing both types. Fatou and \eqref{eq:weight-lim} show that
\(T_L<\infty\) almost surely for these loops. The lower deviation of
\(F_L(\rho)\) below \(T_L\) vanishes in probability by the liminf.
For the upper deviation use the far limsup in
\eqref{eq:weight-lim} and Markov's inequality applied to the
discarded weights, then let \(\eta\downarrow0\). Consequently the
finite sum \(\Psi^{\rho,\eps}(f)\) converges in probability as
\(\rho\downarrow0\) to \(S_\eps(f)=\sum_{L\in\calL_\eps,\,\mathrm{primal}}U_LT_L\).
The absolute bounds on real positive and negative parts and
linearity give the same result for complex \(f\).

Taking an almost surely convergent subsequence at each cutoff,
Fatou and \eqref{eq:continuum-error} give
\[
 \E|S_\eps(f)-\Phi(f)|^2
 \le 2\limsup_{\rho\downarrow0}\Delta(\rho,\eps;f)
 \le C_f\eps^{1+2c}.
\]
Given the coloured ensemble, reveal independent marks in order
of decreasing diameter. The sums \(S_\eps(f)\) are then a martingale
in the filtration containing the ensemble and the revealed labels,
with mean-zero increments. Only finitely many contributing loops
can have diameter above any given positive value. The preceding
bound gives uniform \(L^2\) boundedness, and the \(L^2\) martingale
convergence theorem gives almost sure and \(L^2\) convergence.
The limit is \(\Phi(f)\) by the same bound.
\end{proof}

\appendix
\section{Ratio mixing conditioned on an open arm}
\label{app:mixing}

Write \(\Lambda_a(x)=x+[-a,a]^2\) for the lattice box, taking integer
parts for radii. An outer datum at scale \(b\) consists of a finite
lattice graph \(G\supset\Lambda_b\), a partition boundary condition
\(\chi\), a target \(T\subset V(G)\setminus\Lambda_b\), and a
configuration outside \(E(\Lambda_b)\). For nonempty \(B\subset\Lambda_u\)
let \(P_\Theta\) be the law on \(E(\Lambda_b)\) given the datum and
\(B\leftrightarrow T\), when this event has positive probability.
Paths may use boundary identifications. Revealing other outer edges
and restricting to a smaller box containing \(B\) yields a mixture
of data at the smaller scale.

\begin{lemma}[One-arm ratio mixing]\label{lem:ratio}
There are \(K,C,c>0\) depending on \(q\) such that, for any two data
at scales \(v'\ge v\ge Ku\), \(u\ge1\), with the same \(B\), and
\(X\ge0\) determined by \(E(\Lambda_u)\),
\[
 |P_\Theta[X]-P_{\Theta'}[X]|\le C(u/v)^cP_{\Theta'}[X].
\]
There is a common cylinder limit \(P_\infty^B\) as \(v\to\infty\), with
the same comparison. In infinite volume the comparison to
\(P_\infty^B\) holds uniformly for the inner law given the exterior of
\(\Lambda_v\) and \(B\leftrightarrow T\), for a deterministic target outside
\(\Lambda_v\) or for a measurable union of outside clusters disjoint
from \(\Lambda_{v-1}\) if \(v-1\ge Ku\). It can be integrated against
nonnegative outside weights.
\end{lemma}

The annular coupling is in the tradition of
\cite[Proposition~3.1]{gps-2013} and \cite[Lemma~2.7]{dkk-2020}.
The ratio form uses an inner marginal comparison on coupling failure.

\begin{proof}
Fix \(a\ge1\), \(b\ge Ka\), \(B\subset\Lambda_a\). Given the datum and
the inner configuration \(\omega_{\rm in}\) on \(E(\Lambda_a)\), let
\(p_0\) be the conditional probability of \(B\leftrightarrow T\).
Let \(f_0(\omega_{\rm in})\) be the probability of an arm from \(B\)
to \(\partial\Lambda_{2a}\) inside \(\Lambda_{2a}\), under the wired law
on \(\Lambda_{4a}\) given \(\omega_{\rm in}\).
Let \(g_0(\Theta)\) be the probability, given the exterior datum
before arm conditioning and with all inner edges open, of a path
from \(T\) to \(\partial\Lambda_{4a}\) outside \(E(\Lambda_{4a})\).
Then
\begin{equation}\label{eq:arm-reference}
 c_0f_0(\omega_{\rm in})g_0(\Theta)\le p_0
                          \le f_0(\omega_{\rm in})g_0(\Theta).
\end{equation}
Indeed an arm to \(T\) has both an initial inner piece and a final
outer piece. The probability of the inner piece given the exterior
of \(\Lambda_{4a}\) is at most \(f_0\) by comparison with wired.
Outside \(\Lambda_a\), comparison with all inner edges open gives
the factor \(g_0\). For the lower bound, join the two pieces using
open circuits in the annuli \((3a/2,2a)\) and \((4a,6a)\) and an open
crossing from \(\Lambda_{3a/2}\) to \(\partial\Lambda_{6a}\).
The gluing events lie outside the prescribed inner edges and have
uniform lower bounds by RSW. FKG multiplies these bounds with
the probabilities of both pieces. To compare the inner piece to
\(f_0\), expose an outermost open circuit between \(3a\) and \(4a\)
and its exterior. Its wired inner law dominates the restriction
of the wired \(\Lambda_{4a}\) law, given the same inner edges.
To compare the outer piece to \(g_0\), expose the innermost open
circuit between \(2a\) and \(3a\) and its inside. Its wired outer
law dominates the corresponding restriction of the law with
all inner edges open. The comparison and spatial Markov property
for partition boundary conditions and the uniform crossing bounds
are in \cite[Section~2.1 and Theorem~2.1]{duminil-copin-manolescu-2022}.
At bounded scales integer parts are handled by finite energy.

By unconditioned ratio mixing
\cite[Proposition~2.9]{duminil-copin-manolescu-2022}, for \(K\) large
each \(\omega_{\rm in}\) before arm conditioning has probability
comparable to its probability \(m_a\) under the wired law of
\(\Lambda_{Ka}\). In fact the spatial Markov property gives a
mixture of partitions at outer radius \(Ka\) and the comparison
holds at inner radius \(a\). Multiplying by
\eqref{eq:arm-reference} and normalizing shows that the conditioned
marginal on \(E(\Lambda_a)\) is pointwise between \(c_1 Q_a\) and
\(C_1 Q_a\), where \(Q_a\) has mass proportional to \(m_a f_0\)
and depends only on \(a,B,q\).

By restricting the datum at the larger scale it suffices to compare
equal outer scales \(b\). Put \(a=\lfloor b/K\rfloor\) and
\(b_1=\lfloor a/2\rfloor\), assuming \(b_1\ge Ku\). Let \(D\) be the
presence of an open enclosing circuit between radii \(b_1+1\) and
\(a\). Before imposing the arm this has uniformly positive probability
by RSW, and the increasing arm condition cannot decrease it by FKG.
Thus \(Q_a(D)\) is bounded below by the marginal comparison.
Both conditioned laws on the annular edges of \(\Lambda_a\)
outside \(E(\Lambda_{b_1})\) dominate the subprobability measure equal
to \(c_1 Q_a\) restricted to \(D\) on those edges. Couple the annular
draws to agree in \(D\) with probability bounded below, then complete
each exterior according to its own conditional law.

On coupling success let \(\gamma\) be the common outermost circuit
in the annulus. The induced partition at scale \(b_1\) depends only
on the exposed edges inside \(\gamma\) and its wired vertices:
outside connections that leave the circuit's interior must visit
it. The final part of an arm to the target, after its last visit
to \(\gamma\), depends only on the exposed exterior and exists for
every exterior with positive conditional probability. The arm event
for the inner law reduces exactly to \(B\leftrightarrow\gamma\).
Thus the reduced data agree and the same inner draw can serve both.
On failure, restrict the original data by adding the drawn exteriors.

Repeat at \(b_j=\lfloor v/(2K)^j\rfloor\) until the last scale at
least \(Ku\), with \(K\) an integer. Conditional on past draws each step
has the correct marginals and coalesces with probability bounded
below if they still differ. Coalesced draws remain the same.
The probability of failure at the last scale is \(O((u/v)^c)\).
Both inner expectations of \(X\) there are between
\(c_1 Q_u[X]\) and \(C_1 Q_u[X]\), so their difference on failure is
bounded by \(2C_1 Q_u[X]\). Averaging proves the relative inequality.
Cauchy convergence of cylinder probabilities and passage to the
limit give \(P_\infty^B\) and the corresponding estimate.

In infinite volume condition on the exterior. The spatial Markov law
has wiring induced by the outside clusters, since all clusters
are finite \cite[Definition~4.29 and Theorem~4.31]{grimmett-2006}.
For a deterministic target outside \(\Lambda_v\), use the finite
box \(\Lambda_{v+1}\) with its induced partition. Its target is the
boundary vertices joined to \(T\) without using \(E(\Lambda_v)\).
Fix the intervening layer's edges. A path to the target gives one
to this trace by following its last exit, and the trace represents
paths out to \(T\); excursions outside the finite box are encoded in
its partition. For a union of outside clusters, take its trace on
\(\partial\Lambda_v\), since a path to it exits through that trace.
Use \(\Lambda_{v-1}\) as the inner box and average over the additional
layer. If the arm has positive conditional probability apply the
finite-datum estimate. Otherwise the joint expectation is zero.
Integrating against the exterior weight times the conditional
probability of the arm gives the stated conclusion.
\end{proof}

\section{Arm and cluster-count estimates}
\label{app:estimates}

Write \(\pi(a,b)=\FK(\Lambda_a\leftrightarrow\partial\Lambda_b)\)
for \(0\le a\le b\), and set \(\pi(a,b)=1\) for \(a>b\).
The estimates of
\cite[Propositions~2.2--2.3]{duminil-copin-manolescu-2022} give
quasi-multiplicativity and a priori arm bounds:
\[
 \pi(a,b)\pi(b,d')\asymp\pi(a,d'),\qquad
 c(a/b)^{1/2-c}\le\pi(a,b)\le C(a/b)^c\quad (b\ge a\ge1).
\]
For \(a=0\) compare \(\pi(0,b)\) with \(\pi(1,b)\) by finite
energy. Boxes and discs are comparable by bounded changes of scale
and RSW, so \(\arms(N)\asymp\pi(0,N)\) and
\(A_N(\rho)\asymp\pi(\rho N,N)\) when \(\rho N\ge1\) and \(\rho\) is
small. In particular
\begin{equation}\label{eq:arm-a-priori}
 \pi(a,b)\le C\pi(a,N)(N/b)^{1/2-c}\quad (a\le b\le N),
 \qquad \arms(N)\ge cN^{-1/2+c},\quad A_N(\rho)\ge c\rho^{1/2-c}.
\end{equation}

Two useful consequences of the spatial Markov property are as
follows. First, for increasing events in \(E(\Lambda_b(y))\), the
conditional probability given the exterior of \(\Lambda_{2b}(y)\)
is at most \(C\) times the unconditional probability. Comparison
bounds the conditional probability by the wired law on
\(\Lambda_{2b}(y)\). In the full-plane law an open circuit between
scales \(b\) and \(3b/2\) occurs with probability bounded below.
Given its outermost such circuit and its exterior, the wired
inner law dominates the restriction of the wired \(\Lambda_{2b}(y)\)
law. Bounded radii use finite energy.

Second, in a ratio-two box annulus the number of crossing clusters
of the open edges restricted to the annulus has a geometric tail
uniformly given all exterior edges. This is the argument of
\cite[(3.3)]{duminil-copin-manolescu-2022}: explore the clusters of
inner-boundary vertices in a fixed order, revealing each incident
closed edge before proceeding. After each completed crossing,
the unexplored edges have free boundary in the interior of the
annulus and a partition on the annulus boundary. On this set
the law is stochastically dominated by the restriction of the
fully wired annulus law. Indeed under the latter law the
conditional partition wires the original annular boundary, and
its additional identifications can only increase probabilities.
A further crossing cluster must cross using only the unexplored
edges. The wired annular law has a dual separating circuit with
probability bounded below by RSW and FKG for decreasing events.
Thus the conditional probability of a further crossing at each
stage is at most \(1-c\). Iteration gives the geometric bound.
The same arguments apply to dual crossings and clusters by
self-duality, with the boxes on the shifted lattice.

\begin{lemma}[Lattice bounds]\label{lem:lattice-bounds}
For \(a\ge1\) and integer centres \(x,y\), with \(s=|x-y|_\infty\),
the probability of \(x\leftrightarrow y\) is at most \(C\pi(0,s)^2\).
The probability that \(x\) connects to \(\Lambda_a(y)\) is at most
\(C\pi(0,s)\pi(a,s)\) for \(s\ge16a\). If \(s\ge64a+8\), the
expected number of distinct clusters hitting both
\(\Lambda_a(x)\) and \(\Lambda_a(y)\) is at most \(C\pi(a,s)^2\).
For \(a\le b/8\), the \(m\)-th moment of the number \(Z\) of
full-lattice clusters connecting \(\Lambda_a(y)\) to
\(\partial\Lambda_b(y)\), conditional on the exterior of
\(\Lambda_{2b}(y)\), is at most \(C_m\pi(a,b)\).
\end{lemma}

\begin{proof}
Bound \(Z\) by the product of an inner-arm indicator and the
crossing count in a ratio-two annulus from \(\lfloor b/2\rfloor\)
to \(2\lfloor b/2\rfloor\). The indicator stops one lattice unit
short of the annulus, so is measurable given its exterior.
Different full-lattice crossing clusters give distinct annular
crossing clusters. The geometric tail conditionally bounds every
moment of the count. The first spatial Markov bound above and
quasi-multiplicativity bound the conditional inner-arm probability
by \(C\pi(a,b)\). For a pair use disjoint boxes of outer radius
\(2\lfloor s/8\rfloor\) around the points. There is a local arm
of radius \(\lfloor s/8\rfloor\) in each box; apply the conditional
bound in succession. This also works for one vertex and one
inner box at their indicated separation. If both marked sets are
boxes and \(s\ge64a+8\), bound the number of connecting clusters by
\(Z\) at one box times the local arm indicator at the other,
and apply the count bound before the other arm bound.
For the vertex--vertex estimate at bounded separation,
use finite energy. Scale comparability gives the displayed powers
of \(\pi\).
\end{proof}

\begin{lemma}[Multi-point bound]\label{lem:multipoint}
For distinct lattice vertices \(x_1,\ldots,x_m\), \(m\ge2\), with
\(d_j=\min_{i\ne j}|x_i-x_j|_\infty\), the probability that every
vertex shares its cluster with another marked vertex is at most
\(C^m\prod_j\pi(0,d_j)\). After division by \(\arms(N)^m\) the bound is
\(C^m\prod_j(1\vee N/d_j)^{1/2-c}\).
On a bounded continuum set the corresponding product of
nearest-neighbour powers is integrable for each exponent
\(0\le a<1\).
\end{lemma}

\begin{proof}
For \(d_j\ge64\), the event requires an arm to
\(\partial\Lambda_{\lfloor d_j/8\rfloor}(x_j)\).
The boxes of double those radii are disjoint, so apply the
conditional local comparison successively. When \(d_j<64\)
absorb the omitted factor by finite energy. Apply
\eqref{eq:arm-a-priori}, capping the radial scale at \(N\) by
monotonicity if it is larger. For integrability, majorize the
\(j\)-th factor by \(1+\sum_{i\ne j}|z_j-z_i|^{-a}\)
and expand. There is at most one outgoing edge per index in each
term. Integrate tree leaves first, each with a single integrable
factor. In the remaining directed cycles, a cycle of length two
has power \(2a<2\). In a longer cycle integrate one vertex by
Cauchy--Schwarz with the same powers \(2a\), leaving a path.
These estimates on bounded sets prove integrability.
\end{proof}

\begin{lemma}[Multiplicity and proximity to the outer loop]\label{lem:multiple}
On a compact set of separated centre configurations with minimum
separation at least \(4d_0\), let the discs have radii
\(r_j\rho\), where \(0<r_-\le r_j\le r_+\). Lattice centres are allowed
to be real, and their scaled values converge to the continuum centres.
Let \(M_N^p\) be the number of primal lattice clusters hitting
all discs, and \(Y_N^p=\{M_N^p\ge1\}\), for at least two discs. Then
for \(\rho\) small and \(N\) large,
\[
 \E_{\FK}(M_N^p-1)^+\le
 C(\rho/d_0)^c\log(1/\rho)\FK(Y_N^p).
\]
The corresponding bound holds for the dual type. For the continuum
count \(M_\rho\) of all loops hitting the discs and the count \(T_\rho\)
of types represented, the same bound holds for
\(\E M_\rho-\E T_\rho\), with \(\E T_\rho\) on the right in place of
\(\FK(Y_N^p)\). For equal radii \(\rho\) and \(\rho\le\eta\le d_0/8\),
the expected number of these continuum loops also meeting one given
disc \(B_\eta(z_i)\) with their trace is at most
\[
 C\bigl[(\eta/d_0)^c+\log(1/\rho)(\rho/d_0)^c\bigr]\E T_\rho .
\]
\end{lemma}

\begin{proof}
Two distinct hitting clusters cross the annulus from a box of
radius \(r_+\rho N+1\) around the rounded first centre to radius
of order \(d_0N\). They require a separating dual crossing.
FKG against the increasing hit event bounds
\(\FK(M_N^p\ge2)\) by \(C(\rho/d_0)^c\FK(Y_N^p)\).
Every hitting cluster includes a crossing cluster of a
fixed ratio-two middle annulus, so \(M_N^p\) has a uniform geometric
tail. RSW and FKG give a polynomial lower bound \(c\rho^{C_0}\)
on \(\FK(Y_N^p)\): join inner boxes of radius
\(r_-\rho N/2-1\) to circuits at scale \(d_0N\) using arms and
then connect the circuits by a bounded number of macroscopic
crossings. This uses only the inner and outer box inclusions,
which hold also for real centres and unequal radii.
Split the expectation at \(A\log(1/\rho)\), with \(A\) large so the
geometric remainder is at most \(C\rho^{C_0+c}\).
The dual assertion follows by self-duality. Matching each fixed
finite collection of hitting loops gives a lower bound for the
lattice count in the limit. Fatou and convergence of the number
of represented types give the continuum multiplicity bound.

For the trace restriction, around a counted lattice primal cluster
the adjacent dual cluster contains its enclosing dual circuit.
If the interface comes within \(\eta N\) of the marked centre, the
dual cluster reaches within \(\eta N+O(1)\) and also to distance
of order \(d_0N\): the enclosing circuit meets a ray extending
out from a far point of the primal cluster. The resulting
decreasing dual arm event costs \(C(\eta/d_0)^c\) relative to the
increasing hit event by FKG. The expectation of the trace-restricted
count is at most its probability of being positive plus the
expected excess count already bounded. Repeat for the dual
type. Pass to the limit by Fatou, enlarging the hit disc radii
before matching and then reducing them by continuity.
\end{proof}

\begin{lemma}[Continuum counts]\label{lem:cle-bounds}
Fix \(\eps_1\in(0,1]\), \(r_+>0\), and let \(r\le r_+\rho\).
For small \(\rho\) the expected number of loops of diameter at least
\(\eps_1\) whose augmented gaskets meet both \(B_r(w),B_r(w')\) is
at most \(C p(\rho)^2(s\wedge1)^{-1+2c}\) when
\(s=|w-w'|\ge200r_+\rho\). The expected number hitting one such
disc is at most \(C p(\rho)\eps_1^{-1/2}\).
For \(\rho\le\eta\le\eps_1/256\) the expected number hitting
\(B_\rho(w)\) with their augmented gasket and \(B_\eta(w)\) with their
trace is at most
\[
 C p(\rho)\eps_1^{-1/2}
   \bigl[(\eta/\eps_1)^c+\log(1/\rho)(\rho/\eps_1)^c\bigr].
\]
Both types are included in all the counts.
\end{lemma}

\begin{proof}
A matched lattice cluster can be counted using twice the hitting
radii and half the diameter cutoff. For the first two bounds
apply Fatou and Lemma~\ref{lem:lattice-bounds} with real centres
rounded to the lattice. For two discs the enclosing box radii
are \(2r_+\rho N+1\), and the sup-distance between rounded centres
is at least \(sN/\sqrt2-O(1)\). The threshold \(200r_+\rho\) gives
\(sN/\sqrt2-O(1)\ge64(2r_+\rho N+1)+8\) for large \(N\).
For the one-disc count the outer scale is of order \(\eps_1N\)
since the cluster has diameter at least \(\eps_1N/2\).
Apply \eqref{eq:arm-a-priori}, capping scales larger than \(N\) by
monotonicity, and use \(A_N(\rho)\to p(\rho)\).

For the trace restriction use the following lattice observation.
A cluster of diameter at least \(e\) hitting \(\Lambda_a\), with
\(a\le e/64\), crosses to \(\partial\Lambda_{e/8}\).
If its loop hits \(\Lambda_h\), where \(e\ge64(h+2)\),
the enclosing opposite-type circuit and its adjacent cluster
force an opposite-type arm from \(\Lambda_{h+2}\) to
\(\partial\Lambda_{e/8}\), by the ray argument of
Lemma~\ref{lem:multiple}. FKG bounds the probability of a positive
count by \(C\pi(a,e)((h+2)/e)^c\). For the excess over one, writing
\(Z\) for the crossing count of full clusters from \(\Lambda_a\) to
\(\partial\Lambda_{e/8}\), FKG and a separating dual arm give
\(\FK(Z\ge2)\le C\pi(a,e)(a/e)^c\).
Split the expectation at \(A\log(e/a)\). The geometric tail of the
annulus count between scales of order \(e/16\) and \(e/8\) applies
conditionally on an inner arm, stopped one lattice unit before
that annulus. This bounds the tail by
\(C\pi(a,e)(a/e)^c\) for sufficiently large \(A\).
Thus the sum is at most
\[
 C\pi(a,e)\bigl[((h+2)/e)^c+\log(e/a)(a/e)^c\bigr].
\]
In matching to the continuum take \(e\) arbitrarily close to
\(\eps_1 N\) from below and \(h\le2\eta N+O(1)\),
\(a\le2\rho N+O(1)\). The scale inequalities hold for large \(N\).
Apply Fatou and \eqref{eq:arm-a-priori} to pass to the desired
bound. Self-duality gives the same estimates for both types.
\end{proof}

\begin{lemma}[Integrated loop-count moments]\label{lem:loop-moments}
Fix \(d_0>0\) and let \(Z_\rho(w)\) count the loops of diameter at
least \(d_0\) whose augmented gaskets hit \(B_\rho(w)\).
For every bounded Borel set \(D\) and positive integer \(m\),
\[
 \sup_{0<\rho\le\rho_0}
 \E\left[\left(\frac1{p(\rho)}\int_D Z_\rho(w)\dd w\right)^m\right]<\infty
\]
for sufficiently small \(\rho_0>0\).
\end{lemma}

\begin{proof}
We can take \(d_0\le1\) by lowering the cutoff. Write \(\scal\) for
the regular-variation index before its numerical identification,
and choose \(a=\scal+\theta<1\) with \(\theta>0\).
For distinct \(w_1,\ldots,w_m\), put
\(t_j=\min(d_0,\tfrac12\min_{i\ne j}|w_i-w_j|)\),
with the minimum over the empty set interpreted as infinity.
We bound \(\E\prod_j Z_\rho(w_j)\) by
\(C\prod_j p(\rho)(\rho\vee t_j)^{-a}\).

To handle very close centres, among the more than \(m^2\) intervals
of successive scale factor \(128m\) starting at \(128m\rho\),
choose one \([h,128mh)\) with no pairwise distance. Thus \(h\)
is bounded above by a fixed multiple of \(\rho\).
Group the centres in connected components for the relation
of being at distance \(<h\). Within a group \(G\) distances
are at most \(mh\), and different groups are separated by
at least \(128mh\). For one representative \(w_G\) per group,
set \(r_G=mh+\rho\) and
\(t_G=\min(d_0,\tfrac12\min_{G'\ne G}|w_G-w_{G'}|)\).
The product in the expectation is bounded by the product
of \(Z_{r_G}(w_G)^{|G|}\).

In lattice units let \(s_G=\lfloor t_G N/16\rfloor\).
For small \(\rho\) and large \(N\), any matched cluster counted
at \(w_G\) hits a box of radius \(2r_GN+O(1)\) and crosses the
annulus with radii \(s_G,2s_G\). The cutoff \(d_0\) implies the
outer reach, since \(s_G\le d_0N/16\).
The count is at most the annular crossing count times the
indicator of a corresponding arm stopping one lattice unit
before the annulus. The edges of this product are local to
the box of radius \(2s_G+O(1)\). Given the exterior, its
conditional \(|G|\)-th moment is bounded by
\(C_m\pi(2r_GN+O(1),s_G)\): first use the annular geometric tail
and then the local conditional arm comparison.
For sums of the two types, apply the estimate to each type
and use \((x+y)^k\le2^{k-1}(x^k+y^k)\).
The enlarged boxes of different groups are disjoint. Iterated
conditioning and Fatou in the matching coupling give
\[
 \E\prod_G Z_{r_G}(w_G)^{|G|}
  \le C_m\prod_G \frac{p(2r_G)}{p(t_G/16)} .
\]
Here quasi-multiplicativity turns each finite-scale arm probability
into a ratio of arms to radius \(N\); compare boxes with discs and
use \eqref{eq:fixed-ball}. Bounded scale changes are absorbed by
RSW. Since regular variation gives \(p(2r_G)\le C_mp(\rho)\)
and \(p(t_G/16)\ge c t_G^{a}\), the product is bounded by
\(C_m\prod_G p(\rho)t_G^{-a}\).
The lower bound on \(p\) here follows by iterating
\(p(t/2)/p(t)\to2^{-\scal}\) and using monotonicity.

For a singleton group, \(t_G\ge\rho\vee t_j\).
In a larger group, each index has a neighbour at scale at most
\(h\), so \(\rho\vee t_j\le C_m\rho\).
Also \(p(\rho)\rho^{-a}\) is bounded below, by the same iterated
lower bound with exponent \(\scal+\theta/2\).
Thus the product of the individual factors in a larger group
dominates a constant times \(p(\rho)t_G^{-a}\).
This proves the pointwise product bound. Integrate over \(D^m\)
and apply the integrability in Lemma~\ref{lem:multipoint}, with
\(t_j\) capped at \(d_0\), to finish.
\end{proof}


\begin{thebibliography}{99}
\bibitem{acs-2021}
M. Ang, G. Cai, X. Sun, B. Wu.
\newblock Integrability of Conformal Loop Ensemble: Imaginary DOZZ Formula and Beyond.
\newblock \href{https://arxiv.org/abs/2107.01788v4}{arXiv:2107.01788v4}.

\bibitem{adhlm-2026}
E. Averous, H. Duminil-Copin, T. He, P. Lammers, I. Manolescu.
\newblock Conformal invariance of the planar four-state Potts model and its random-cluster representation.
\newblock Preprint, 2026.
\newblock \href{https://arxiv.org/abs/2610.08507v1}{arXiv:2610.08507v1}.

\bibitem{beffara-duminil-copin-2012}
V. Beffara, H. Duminil-Copin.
\newblock The self-dual point of the two-dimensional random-cluster model is critical for $q\ge1$.
\newblock {\em Probab. Theory Related Fields 153(3--4):511--542}, 2012.
\newblock \href{https://doi.org/10.1007/s00440-011-0353-8}{doi:10.1007/s00440-011-0353-8}; \href{https://arxiv.org/abs/1006.5073v2}{arXiv:1006.5073v2}.

\bibitem{cahen-garban-sepulveda-2026}
P. Cahen, C. Garban, A. Sep\'ulveda.
\newblock The critical Ising magnetization field can be reconstructed from its $+/-$ interfaces.
\newblock Preprint, 2026.
\newblock \href{https://arxiv.org/abs/2610.02064v1}{arXiv:2610.02064v1}.

\bibitem{cgn-2015}
F. Camia, C. Garban, C. M. Newman.
\newblock Planar Ising magnetization field I. Uniqueness of the critical scaling limit.
\newblock {\em Annals of Probability 43(2), 528--571}, 2015.
\newblock \href{https://doi.org/10.1214/13-AOP881}{doi:10.1214/13-AOP881}; \href{https://arxiv.org/abs/1205.6610v5}{arXiv:1205.6610v5}.

\bibitem{camia-newman-2009}
F. Camia, C. M. Newman.
\newblock Ising (conformal) fields and cluster area measures.
\newblock {\em Proc. Natl. Acad. Sci. USA} (2009), \href{https://doi.org/10.1073/pnas.0900700106}{doi:10.1073/pnas.0900700106}; \href{https://arxiv.org/abs/0812.4030v1}{arXiv:0812.4030v1}.

\bibitem{camia-conijn-kiss-2019}
F. Camia, R. Conijn, D. Kiss.
\newblock Conformal measure ensembles for percolation and the FK-Ising model.
\newblock \href{https://arxiv.org/abs/1507.01371v3}{arXiv:1507.01371v3}.

\bibitem{camia-feng-2024}
F. Camia, Y. Feng.
\newblock Conformal covariance of connection probabilities in the 2D critical FK-Ising model.
\newblock \href{https://arxiv.org/abs/2411.01467v2}{arXiv:2411.01467v2}, 2025.

\bibitem{camia-2024}
F. Camia.
\newblock Conformal covariance of connection probabilities and fields in 2D critical percolation.
\newblock {\em Comm. Pure Appl. Math. 77(3) (2024) 2138--2176}, 2024.
\newblock \href{https://doi.org/10.1002/cpa.22171}{doi:10.1002/cpa.22171}; \href{https://arxiv.org/abs/2203.08167v3}{arXiv:2203.08167v3}.

\bibitem{delfino-viti-2011}
G. Delfino, J. Viti.
\newblock Potts q-color field theory and scaling random cluster model.
\newblock {\em Nucl. Phys. B 852 (2011) 149--173}, 2011.
\newblock \href{https://doi.org/10.1016/j.nuclphysb.2011.06.012}{doi:10.1016/j.nuclphysb.2011.06.012}; \href{https://arxiv.org/abs/1104.4323v2}{arXiv:1104.4323v2}.

\bibitem{duminil-copin-manolescu-2022}
H. Duminil-Copin, I. Manolescu.
\newblock Planar random-cluster model: scaling relations.
\newblock \href{https://arxiv.org/abs/2011.15090v1}{arXiv:2011.15090v1}, 2020.

\bibitem{dkk-2020}
H. Duminil-Copin, K. K. Kozlowski, D. Krachun, I. Manolescu, M. Oulamara.
\newblock Rotational invariance in critical planar lattice models.
\newblock \href{https://arxiv.org/abs/2012.11672v2}{arXiv:2012.11672v2}.

\bibitem{dst-2017}
H. Duminil-Copin, V. Sidoravicius, V. Tassion.
\newblock Continuity of the phase transition for planar random-cluster and Potts models with $1\le q\le4$.
\newblock \href{https://arxiv.org/abs/1505.04159v1}{arXiv:1505.04159v1}.

\bibitem{gps-2013}
C. Garban, G. Pete, O. Schramm.
\newblock Pivotal, cluster and interface measures for critical planar percolation.
\newblock {\em J. Amer. Math. Soc.} 26 (2013), 939--1024. \href{https://arxiv.org/abs/1008.1378v5}{arXiv:1008.1378v5}.

\bibitem{grimmett-2006}
G. Grimmett.
\newblock The Random-Cluster Model.
\newblock {\em Grundlehren der mathematischen Wissenschaften}, 2006.
\newblock \href{https://doi.org/10.1007/978-3-540-32891-9}{doi:10.1007/978-3-540-32891-9}.

\bibitem{gmq-2021}
E. Gwynne, J. Miller, W. Qian.
\newblock Conformal invariance of $\mathrm{CLE}_\kappa$ on the Riemann sphere for $\kappa\in(4,8)$.
\newblock {\em Int. Math. Res. Not. IMRN 2021(23):17971--18036}, 2021.
\newblock \href{https://doi.org/10.1093/imrn/rnz328}{doi:10.1093/imrn/rnz328}; \href{https://arxiv.org/abs/1811.00514v2}{arXiv:1811.00514v2}.

\bibitem{cdh-2026}
H.-B. Chen, H. Duminil-Copin, T. He, F. Jacopin, D. Krachun, I. Manolescu, J. Xia.
\newblock Critical exponents for planar random-cluster model with cluster-weight $q=4$.
\newblock Preprint, 2026.
\newblock \href{https://arxiv.org/abs/2605.30030v1}{arXiv:2605.30030v1}.

\bibitem{chen-xia-2026}
H.-B. Chen, J. Xia.
\newblock Multi-point functions of a full-plane two-state fuzzy 4-Potts model.
\newblock Preprint, 2026.
\newblock \href{https://arxiv.org/abs/2605.31374v2}{arXiv:2605.31374v2}.

\bibitem{miller-schoug}
J. Miller, L. Schoug.
\newblock Existence and uniqueness of the conformally covariant volume measure on conformal loop ensembles.
\newblock \href{https://arxiv.org/abs/2201.01748}{arXiv:2201.01748}.

\bibitem{mww-2015}
J. Miller, S. S. Watson, D. B. Wilson.
\newblock The conformal loop ensemble nesting field.
\newblock {\em Probab. Theory Related Fields}, 2015.
\newblock \href{https://doi.org/10.1007/s00440-014-0604-6}{doi:10.1007/s00440-014-0604-6}; \href{https://arxiv.org/abs/1401.0218v2}{arXiv:1401.0218v2}.

\bibitem{miller-yuan-2026}
J. Miller, Y. Yuan.
\newblock Minkowski content construction of the CLE gasket measure.
\newblock Preprint, 2026.
\newblock \href{https://arxiv.org/abs/2604.13845v2}{arXiv:2604.13845v2}.

\bibitem{fk-loop-limit}
OpenAI.
\newblock Conformal Limits of Critical Square-Lattice Random-Cluster Interfaces.
\newblock Preprint, October 5, 2026. \href{https://github.com/openai/math/blob/4eaee87/preprints/Conformal-Limits-of-Critical-Square-Lattice-Random-Cluster-Interfaces-October-5-2026/paper.pdf}{Preprint PDF}.

\bibitem{fk-occupation}
OpenAI.
\newblock Natural Occupation Measures for Critical Square-Lattice FK Interfaces.
\newblock Preprint, October 5, 2026.
\href{https://github.com/openai/math/blob/4eaee87/preprints/Natural-Occupation-Measures-for-Critical-Square-Lattice-FK-Interfaces-October-5-2026/natural-occupation-measures-critical-square-lattice-fk-interfaces.pdf}{Preprint PDF}.

\bibitem{pommerenke}
C. Pommerenke.
\newblock Boundary Behaviour of Conformal Maps.
\newblock Grundlehren der mathematischen Wissenschaften 299, Springer, 1992.

\bibitem{dmmy-2026}
I. {\DJ}ankovi\'c, M. Markering, J. Miller, Y. Yuan.
\newblock The scaling limit of random walk and the intrinsic metric on planar critical percolation.
\newblock Preprint, 2026.
\newblock \href{https://arxiv.org/abs/2604.14122v1}{arXiv:2604.14122v1}.
\end{thebibliography}
\end{document}